\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sums of two squares in totally real Galois extensions},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Sums of two squares in totally real\\Galois extensions}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct computable totally real Galois extensions of
the rationals with isomorphic Galois groups in which
quadratic solubility has any prescribed computably
enumerable Turing degree.
The degree is already attained by asking which of a
sequence of primes are sums of two squares, even of
algebraic integers.
We arrange that a central involution removes a local
obstruction at one prime, and that ramification at two
other primes makes univariate factorisation effective.
The degree of the quadratic decision problem persists
in every finite totally real extension.
\end{abstract}
\section*{AI Disclosure}
The author proposed the problem and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested the finite example.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Consider the circle \(X^2+Y^2=631\). It acquires
an integral point on adjoining \(\sqrt{631}\) to
\(\Q\). Yet there is a finite totally real Galois
extension containing an integral point in which every
point has degree at least twelve. Its Galois group acts
on six pairs, and the involution interchanging both
members of every pair simultaneously accounts for
the lower bound. We use infinitely many such fields to
ask what the Galois group of an algebraic extension
tells us about the decision problem for its circles.

\subsection{Background}

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established undecidability
over the integers with no bound on the number of
variables. Koymans and Pagano~\cite{KP22} treated
infinite rings finitely generated over \(\Z\).
Alp\"oge, Bhargava, Ho and Shnidman~\cite{ABHS52}
proved undecidability for all rings of integers of
number fields using rank stability for abelian varieties.
For few unknowns the domain matters. The preprint
of Sun and Xie~\cite[Theorem 1.1 and Corollary 1.1]{SX}
treats three ordinary integers and one nonnegative
integer, four nonnegative integers and five ordinary
integers. Our fields have infinite degree. Our results
leave open the cases of three and four unrestricted
ordinary integers.

Miller~\cite{RM19} used subrings of the rationals to
study the Turing degrees of Diophantine problems.
Here we admit all algebraic integers of the chosen
field and require no denominators for positive instances.
At each finite layer, quadratic solubility over the
field is decidable by local tests~\cite{Quad51}.
The difficulty in the union is deciding whether a
local obstruction disappears later. We control this
event using a prime polynomial estimate for simultaneous
leading coefficients and residue classes over finite
fields~\cite{Gor52}.

\subsection{Main results}

\begin{definition}\label{def:notation52}
Fix an effective listing \((W_a)_{a\ge0}\) of all
computably enumerable sets of nonnegative integers
and a computable pairing \(j=\langle a,e\rangle\)
with computable inverse. A problem has Turing degree
\(W_a\) when it and membership in \(W_a\) are computable
from one another with an oracle. A computable field
has effective codes, equality and field operations.
A splitting algorithm factors univariate polynomials.
Write \(\mathcal O_E\) for the elements of \(E\) integral
over \(\Z\). Let \(\mathcal R_d\) consist of numbers
obtainable in finite towers over \(\Q\), each step of
degree at most \(d\) or with solvable normal closure
over the preceding field.
\end{definition}

We give the construction for any specified \(b\ge1\).
It assigns distinct primes \(p_{a,e}\equiv7\bmod8\)
computably. When \(e\) enters \(W_a\), the construction
uses an even integer \(n_j>\max(5,b)\) and a pair of
independent Galois fields. The integer \(n_j\) increases
strictly in processing order. Figure~\ref{fig:pair52}
shows how the same pair is used in different fields.

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Field & First factor & Second factor & Local degree at \(p_{a,e}\)\\
\midrule
\(N\) & \(L_j^+\) & \(D_j^+\) & odd\\
\(F_a\) & \(L_j\) & \(D_j^+\) & even\\
\(F_{a'}\), \(a'\ne a\) & \(L_j^+\) & \(D_j\) & odd\\
\(U_\infty\) & \(L_j\) & \(D_j\) & even\\
\bottomrule
\end{tabular}
\caption{A pair for \(j=\langle a,e\rangle\) with \(e\in W_a\).
Both factors have the same group of signed permutations.
The superscript \(+\) fixes the simultaneous sign change.
Parity refers to finite truncations containing the indicated
contributions. Every other pair contributes odd local degree
at this prime.}
\label{fig:pair52}
\end{figure}

\begin{restated}{th:common52}
For each \(b\ge1\) the fields in Definition~\ref{def:fields52}
are computable totally real Galois extensions of \(\Q\)
with splitting algorithms. They satisfy
\[
 N\subseteq F_a\subseteq U_\infty,\qquad
 N\cap\mathcal R_b=F_a\cap\mathcal R_b
                        =U_\infty\cap\mathcal R_b .
\]
The group over \(N\) of \(U_\infty\) is elementary abelian
of exponent two, and the profinite groups
\(\operatorname{Gal}(F_a/\Q)\) are mutually isomorphic.
For all \(a,e\),
\begin{equation*}
 e\in W_a\iff p_{a,e}\in\{x^2+y^2:x,y\in\mathcal O_{F_a}\}
          \iff p_{a,e}\in\{x^2+y^2:x,y\in F_a\}.
\end{equation*}
On an affirmative input put \(n=n_{\langle a,e\rangle}\).
Among all such field points the least degree of
\(\Q(x,y)\) is \(2n\), the least degree of its normal
closure is \(2^n n!\), and the least \(d\) with
\(x,y\in\mathcal R_d\) is \(n\). One integral point
attains all three minima.
\end{restated}

For the opening example let \(\theta\) be a root of
\(Y^6-24Y^4+Y^3+144Y^2+Y-126\). The roots are all
in \((-4,4)\), so \((4\theta)^2<256<631\) at every
embedding. Taking the normal closure after adjoining
\(\sqrt{631-16\theta^2}\) gives a field with the three
minima \(2\cdot6=12\), \(2^6\cdot6!=46080\) and \(6\),
respectively. We verify the local computations in
Example~\ref{ex:sextic52}.

\begin{restated}{th:quad52}
For every \(a\) and every finite totally real extension
\(E/F_a\), solubility of one inhomogeneous quadratic
equation over \(E\), with any number of unknowns and
coefficients in \(E\), has Turing degree \(W_a\).
This degree is already attained on the circles
\(X^2+Y^2=p_{a,e}\), and on the ternary equations
\(X^2+Y^2-p_{a,e}Z^2=p_{a,e}\), also over any ring
between \(\mathcal O_E\) and \(E\).
Over \(E\) the restriction to quadratic parts of
rank at least four is decidable.
Over every finite extension of \(N\), quadratic
solubility in all ranks is decidable.
\end{restated}

Taking a complete computably enumerable set gives
undecidability in two unknowns of degree two. Neither
parameter can be lowered. In three and four unknowns
distinguishing empty from Zariski dense sets of
integral points is undecidable even for quadrics with
smooth projective closure (Corollary~\ref{cor:arity52}).

\section{A local obstruction in a Galois extension}
\label{sec:block52}

For an even integer \(n\ge6\) write
\[
 V_n=\F_2^n,\qquad G_n=V_n\rtimes S_n,\qquad
 c_n=(1,\ldots,1)\in V_n,\qquad \bar G_n=G_n/\langle c_n\rangle .
\]
Permutations act by permuting coordinates. We view \(G_n\)
as the group of permutations of \(n\) pairs, with an
independent interchange in each pair. The simultaneous
interchange \(c_n\) is central. Its role is to force any
point of a circle to generate a field of large degree.

\begin{lemma}\label{lem:index52}
If \(H\le G_n\) and \(c_n\notin H\), then
\([G_n:H]\ge 2n\), and \(H\) contains no nonidentity
normal subgroup of \(G_n\). The bound is sharp.
\end{lemma}
\begin{proof}
Write \(P\) for the image of \(H\) in \(S_n\), and
\(D=H\cap V_n\). If \([S_n:P]\ge n\), use
\([G_n:H]=[S_n:P][V_n:D]\). Otherwise the action on the
cosets of \(P\) has a nontrivial kernel by cardinality.
Simplicity of \(A_n\) and triviality of its centraliser
in \(S_n\) imply \(P\supseteq A_n\). The space \(D\)
is stable under \(P\). Any nonconstant vector, added
to a translate by a three-cycle meeting both values,
gives a vector of weight two for a suitable such cycle.
The \(A_n\)-translates then span the space of even
weight, which contains \(c_n\) since \(n\) is even.
Thus \(D=0\) and \(2^n\ge2n\).

If a normal subgroup contains an element with a nontrivial
permutation, commuting it with a suitable single interchange
gives a vector of weight two. A nonzero normal subgroup
contained in \(V_n\) contains \(c_n\) by the same vector
argument. Finally the stabiliser of one letter in the
action on \(2n\) letters has index \(2n\) and omits \(c_n\).
\end{proof}

\paragraph{Polynomials over finite fields.}
We use the following consequence of the prime polynomial
estimate for Hayes characters. The leading coefficients
will keep all roots real after lifting. The residue class
at a quadratic polynomial will control a square root in
an unramified extension.

\begin{lemma}\label{lem:hayes52}
Fix a finite field \(\F_q\) and a monic polynomial \(M\)
of degree at most two, allowing \(M=1\). For all sufficiently
large \(n\), a monic irreducible polynomial of degree
\(d\in\{n,n-1,n-2\}\) can be chosen with any prescribed
first \(\lfloor n/4\rfloor\) coefficients below the leading
term and any prescribed invertible residue modulo \(M\).
\end{lemma}
\begin{proof}
Put \(l=\lfloor n/4\rfloor\). There are \(q^l\varphi(M)\)
invertible classes for this relation, where \(\varphi(M)\)
counts units modulo \(M\) and \(\varphi(1)=1\).
By character orthogonality and the nonprincipal estimate
of Gorodetsky~\cite[(3.3) and Lemma 3.1]{Gor52}, the
number in each class is
\[
 \frac{\#\{\text{monic irreducibles of degree }d\}}
      {q^l\varphi(M)}
   + O\left(\frac{l+\deg M+1}{d}\,q^{d/2}\right).
\]
Here \(d>2\) so no such irreducible divides \(M\).
The numerator of the main term is
\((q^d+O(q^{d/2}))/d\), by counting elements of
\(\F_{q^d}\) of degree \(d\). The main term dominates.
A finite search suffices. If a monic factor of degree
one or two has already been specified, the first \(l\)
coefficients of the complementary factor are determined
successively by those of the product.
\end{proof}

\begin{proposition}\label{prop:block52}
Fix a prime \(p>256\) congruent to \(7\bmod8\) and
a finite set \(S\) of odd primes excluding \(p\).
Let \(Q,T,U\) be three other distinct odd primes, outside
\(S\cup\{p\}\), with \(p\) a square modulo \(T\).
For every sufficiently large even \(n\) there is a
totally real Galois extension \(L/\Q\) of group \(G_n\)
with the following properties. Write \(L^+=L^{\langle c_n\rangle}\).
\begin{enumerate}
\item There is a point \((x,y)\in\mathcal O_L^2\)
of \(x^2+y^2=p\) with \([\Q(x,y):\Q]=2n\).
\item At \(p\) the extension is unramified. Its decomposition
group has Sylow \(2\)-subgroup \(\langle c_n\rangle\).
At every \(q\in S\) the extension is unramified of odd
local degree.
\item At \(2\) the completion of \(L\) is the compositum
of an unramified extension of odd degree and \(\Q_2(i)\).
The completion of \(L^+\) is its unramified part.
\item Inertia at \(T\) contains a single interchange,
and inertia at \(Q\) projects onto a transposition in
\(S_n\). Every nontrivial Galois subextension ramifies
at \(Q\) or \(T\).
\end{enumerate}
The data can be found effectively, also when finitely
many instances require the same \(n\).
\end{proposition}
\begin{proof}
We construct a monic polynomial \(f\in\Z[Y]\) of degree
\(n\), with roots \(\theta_j\) in \((-4,4)\). Let
\[
              g(Y)=p-16Y^2,\qquad
 L=\Q\big(\theta_j,\sqrt{g(\theta_j)}:1\le j\le n\big).
\]
All radicands will be positive at every embedding.
Use the integral monic polynomials
\(C_k(Y)=2\cdot2^k T_k(Y/4)\) for \(k\ge1\), with
\(T_k(\cos t)=\cos(kt)\), and use \(1\) in degree zero.
Integrality follows from the recurrence starting at
\(2,Y\), with next term \(Y C_k-4 C_{k-1}\) before
the degree-zero replacement. At every modulus below
we keep the first \(l=\lfloor n/4\rfloor\) coefficients
of \(C_n\) below its leading term.

\paragraph{Odd local degrees.}
For \(q\in S\) choose \(a\in\F_q\) with \(g(a)\)
a nonzero square. Indeed \(X^2+Y^2=p\) has
\(q-\chi_q(-1)\) points over \(\F_q\), by the norm map
in the nonsplit case and a product in the split case,
where \(\chi_q\) is the quadratic character. At most two
have \(Y=0\), and for \(q=3\) the count is four.
Take \(4a=X\). Prescribe
\[
                   f=(Y-a)h\bmod q
\]
with \(h\) monic irreducible of odd degree \(d=n-1\).
For a root \(\beta\) of \(h\) and the two roots
\(\alpha_1,\alpha_2\) of \(g\) in the algebraic closure,
\[
      N_{\F_{q^d}/\F_q}\big(g(\beta)\big)
                 =(-16)^d h(\alpha_1)h(\alpha_2).
\]
The product on the right after the scalar is the norm
of the residue of \(h\) in the separable quadratic algebra
defined by \(g\). On units this norm surjects onto
\(\F_q^\times\) in both cases. Prescribe a residue
making the displayed norm one, using
Lemma~\ref{lem:hayes52} with the monic associate of \(g\).
In a finite field of odd characteristic an element is a
square precisely when its norm to the ground field is a
square, by Euler's criterion. All square roots thus lift
in the unramified extension of degree \(d\).

\paragraph{Two special completions.}
At \(p\) prescribe one nonzero linear root and an
irreducible factor of degree \(n-1\). Each reduced
radicand is \(-(4\theta_j)^2\ne0\). The roots of \(f\)
therefore lie in the unramified extension of odd degree
\(n-1\), and over that field the radicands all give the
same unramified quadratic extension. Its involution
is exactly \(c_n\). At two prescribe the same factor
degrees, allowing the linear root to be zero. In the
unramified extension of degree \(n-1\) each
\(-g(\theta_j)\) is \(1\bmod 8\), hence a square by
Hensel's lemma at \(1\). Adjoining the square roots
adjoins \(i\), with the same simultaneous interchange.
The quadratic extension here is ramified.

\paragraph{Forcing the group.}
At \(U\) take \(f\) irreducible. At \(Q\) prescribe
\(f=Y^2 h\bmod Q\) with \(h\) irreducible of degree
\(n-2\), choosing the constant term modulo \(Q^2\) with
valuation one. Hensel factorisation lifts the two
coprime factors. The quadratic is Eisenstein while
the other factor splits over an unramified field.
Inertia interchanges just the two roots of the quadratic
in the action on the \(\theta_j\). At \(T\) let \(a\)
be a root of \(g\bmod T\). Prescribe
\(f=(Y-a)h\bmod T\) with \(h\) irreducible of degree
\(n-1\). At the lift of \(a\) solving \(g=0\bmod T^2\)
make \(f\) divisible by \(T\) exactly once by choosing
its constant term modulo \(T^2\). The simple root
of \(f\) lifting \(a\) then gives a radicand of
valuation one by the unit derivatives of \(f,g\).
The other radicands are units. Thus inertia interchanges
just one pair of square roots.

The reductions at \(U\) and \(p\) give a transitive
group on \(n\) roots containing an \((n-1)\)-cycle.
It is doubly transitive, so the transposition at \(Q\)
gives every transposition by conjugation. The projection
is \(S_n\). Conjugating the interchange at \(T\) gives
all of \(V_n\), proving the group assertion. These
two inertia groups normally generate \(G_n\), since
their normal closure contains \(V_n\) and surjects
onto \(S_n\). Each pair
\((4\theta_j,\sqrt{g(\theta_j)})\) has orbit of size
\(2n\). Both entries are integral.

\paragraph{Lifting with real roots.}
The reductions exist by Lemma~\ref{lem:hayes52}.
At \(Q^2,T^2\) lift the leading coefficients unchanged,
and impose the required conditions on the constant.
Write \(m=2pUQ^2T^2\prod_{q\in S}q\). By the Chinese
remainder theorem and triangularity in the monic basis
we can take
\[
          f=C_n+u_0+\sum_{k=1}^{n-l-1}u_k C_k,
                           \qquad |u_k|\le m.
\]
On \([-4,4]\) the correction is at most
\(m(1+2\sum_{k=1}^{n-l-1}2^k)<2^{n+1}\) for large
\(n\), since \(m\) is fixed. At \(4\cos(j\pi/n)\),
\(0\le j\le n\), the leading term alternates between
\(\pm2^{n+1}\). This gives \(n\) distinct real roots
in the required interval. Testing successively larger
even degrees and finitely many residue classes at each
degree works for any finite list of instances.
\end{proof}

\section{Quadratic equations in a common Galois extension}
\label{sec:universe52}

We now vary the places at which the central involution
survives. Two independent extensions of equal group
at each step will let us vary the quadratic decision
problem while keeping the profinite group over \(\Q\)
unchanged up to isomorphism.

Fix a uniform enumeration \((W_a)_{a\ge0}\) of the computably
enumerable subsets of \(\Z_{\ge0}\), including a specified
index for the empty set. Index pairs \((a,e)\) by a computable
bijection \(j=\langle a,e\rangle\) with computable inverse.
Write \(J=\{\langle a,e\rangle:e\in W_a\}\). Fix also
a positive integer \(b\). All fields lie in one computable
algebraic closure of \(\Q\). We use exact algebraic number
arithmetic, with a real embedding for our totally real
fields. A splitting algorithm factors univariate polynomials
over the indicated field.

\paragraph{Choice of primes and finite fields of definition.}
List the finite totally real Galois extensions of \(\Q\)
effectively, allowing repetitions. For instance take splitting
fields of separable monic integer polynomials with all roots
real. At stage \(s=0,1,\ldots\) perform the following operations
in order.

\begin{enumerate}
\item Assign to \(j=s\) a prime \(p_j>256+s\) congruent
to \(7\bmod 8\), larger than all previously assigned and
auxiliary primes. Make it split completely in all fields
constructed so far and in the first \(s+1\) fields of the
list. Apply Chebotarev~\cite[Chapter 8]{Cheb51} to the
compositum of these totally real Galois fields with
\(\Q(\zeta_8)\), using complex conjugation. Its restrictions
are the identity on the real fields and inversion on
\(\zeta_8\). Enumeration and finite splitting tests suffice.
\item Process, in increasing order, all previously unprocessed
\(j\le s\) seen in the first \(s\) steps of the enumeration
of \(J\). For each such \(j\) take two instances of
Proposition~\ref{prop:block52}. Use \(p_j\) for the first
and a fresh prime \(r_j\equiv7\bmod8\) larger than
\(256+s\) and all assigned primes for the second.
In the first instance include in \(S\) every odd prime
at most \(s\) except its own target, all other assigned
primes and \(r_j\). In the second include all odd primes
at most \(s\) and all assigned primes \(p_i\), \(i\le s\).
\item For both instances take disjoint triples \(Q,T,U\)
larger than \(s\), all primes just specified and every
prime ramified in the previously constructed fields,
including earlier pairs in this stage. Such \(T\) exist
by complete splitting in a quadratic field. Include
each triple among the other instance's primes in \(S\).
Choose one common even \(n_j>\max(b,s,5)\), strictly
increasing in order of processing, and construct the two
fields \(L_j,D_j\). Use the superscript \(+\) for the
fixed field of the central involution in either field.
\end{enumerate}

These finite operations are a single algorithm, with
no oracle. We always choose unused auxiliary primes.
Only \(j\in J\) receive a pair. Every finite initial
segment of pairs gives the direct product of its
Galois groups. Indeed each new field meets the preceding
compositum in a Galois extension unramified at its
two special primes \(Q,T\), hence trivially. For the
second member of a pair we used the extra primes in
the first member's set \(S\). This proves linear
disjointness by induction.

\begin{definition}\label{def:fields52}
Let \(U_\infty\) be the compositum of all \(L_j,D_j\),
and \(N\) the compositum of all \(L_j^+,D_j^+\).
For each \(a\) let \(F_a\) contain \(N\) and, from each
pair, exactly the following full factor, taking their
compositum with \(N\) according to the rule
\[
          L_j\quad\text{if } j=\langle a,e\rangle
               \text{ for some }e,\qquad
          D_j\quad\text{otherwise}.
\]
Write \(p_{a,e}=p_{\langle a,e\rangle}\). The truncation
of any of these fields at stage \(s\) uses only pairs
processed through that stage.
\end{definition}

\begin{lemma}\label{lem:factor52}
The fields \(N,F_a,U_\infty\) are uniformly computable
and admit splitting algorithms. The same holds after
forming their composita with any specified number
field \(B\). Integrality over \(\Z\) is decidable.
\end{lemma}
\begin{proof}
Let \(A\) be one of these infinite fields. Truncations
are computable number fields by finite Galois theory.
For a finite calculation, take a finite Galois extension
\(C/\Q\) containing \(B\) and all algebraic numbers
in the calculation, including any polynomial roots
under consideration. Pass to a stage \(s\) larger than
all rational primes ramified in \(C\). At every later
step \(Q,T\) are unramified in the compositum of \(C\)
with the earlier full factors, since they are unramified
in each field separately.
Thus each later full factor is linearly disjoint
from that compositum. The same applies to its chosen
subfield.

Writing \(A_s\) for the truncation gives
\(C\cap BA=C\cap BA_s\), by applying this disjointness
to successive finite extensions and taking the union.
This tests membership, so standard algebraic number
codes give a computable presentation. For a polynomial
over \(BA\), include its coefficients and roots in
\(C\), and start after the coefficients occur. No
new monic factor can appear, since its coefficients
would be in \(C\cap BA\). Factor over the finite layer.
The minimal polynomial over \(\Q\) tests integrality.
\end{proof}

\begin{lemma}\label{lem:prime52}
For \(j=\langle a,e\rangle\) the following hold.
\begin{enumerate}
\item If \(e\notin W_a\), every finite truncation of
\(F_a\) is unramified of odd local degree at \(p_j\).
\item If \(e\in W_a\), every truncation of \(F_a\)
or \(U_\infty\) containing the pair for \(j\) is
unramified at \(p_j\). The unique involution of a
decomposition group there is \(c_{n_j}\) in \(L_j\)
and the identity in every other factor.
\item At \(p_j\) all finite truncations of \(N\) are
unramified of odd local degree.
\end{enumerate}
\end{lemma}
\begin{proof}
Before assignment, the prime splits completely by choice.
All subsequent factors have odd unramified local degree
there except possibly \(L_j\), by the sets \(S\).
Composita of unramified local extensions have degree the
least common multiple of the degrees. In \(L_j\) the
order of Frobenius is \(2(n_j-1)\), and the involution
acts as in Proposition~\ref{prop:block52}. Passage to
\(L_j^+\) removes this factor of two.
\end{proof}

The next theorem compares the fields both as extensions
of \(\Q\) and as subfields of one fixed algebraic closure.
For the latter comparison let \(\mathcal R_d\) consist of
the numbers obtainable from \(\Q\) in a finite tower in
which each step has degree at most \(d\) or has solvable
normal closure over the preceding field. There is no
bound on the degrees of the solvable steps.

\begin{theorem}\label{th:common52}
For each \(b\ge1\) the fields in Definition~\ref{def:fields52}
are computable totally real Galois extensions of \(\Q\)
with splitting algorithms. They satisfy
\[
 N\subseteq F_a\subseteq U_\infty,\qquad
 N\cap\mathcal R_b=F_a\cap\mathcal R_b
                        =U_\infty\cap\mathcal R_b .
\]
The group over \(N\) of \(U_\infty\) is elementary abelian
of exponent two, and the profinite groups
\(\operatorname{Gal}(F_a/\Q)\) are mutually isomorphic.
For all \(a,e\),
\begin{equation*}
 e\in W_a\iff p_{a,e}\in\{x^2+y^2:x,y\in\mathcal O_{F_a}\}
          \iff p_{a,e}\in\{x^2+y^2:x,y\in F_a\}.
\end{equation*}
On an affirmative input put \(n=n_{\langle a,e\rangle}\).
Among all such field points the least degree of
\(\Q(x,y)\) is \(2n\), the least degree of its normal
closure is \(2^n n!\), and the least \(d\) with
\(x,y\in\mathcal R_d\) is \(n\). One integral point
attains all three minima.
\end{theorem}
\begin{proof}
Computability follows from Lemma~\ref{lem:factor52}.
In the product of the two groups at each pair, the
kernel for \(N\) is the product of their central groups
of order two. The group of \(F_a\) over \(\Q\) is,
up to interchanging the two factors in a pair,
\[
                   \prod_{j\in J}(G_{n_j}\times\bar G_{n_j}).
\]
The topology is the product topology by finite linear
disjointness.

For a negative input, \(-1\) is nonsquare in every
residue field above \(p_j\) by Lemma~\ref{lem:prime52},
since \(p_j\equiv3\bmod4\). A nonzero sum of two
squares has even valuation, by dividing both entries
by the same uniformiser power until at least one is
a unit. The valuation of \(p_j\) is one. This excludes
every field point. On a positive input the full factor
\(L_j\) supplies the integral point.

Take any point in a finite full truncation containing
\(L_j\), and let \(H\) be its stabiliser in the product
group \(P\). If \(H\) contained \(c_n\) in that factor,
with identity elsewhere, then the field of the point
would be in the fixed field of this involution. That
fixed field has odd unramified local degree at \(p_j\),
which is impossible. Consequently
\[
 [P:H]\ \ge\ [G_n:H\cap G_n]\ \ge\ 2n.
\]
The kernel of the action on the conjugates of the point
meets \(G_n\) trivially by Lemma~\ref{lem:index52}.
Hence the Galois group of the normal closure contains
a copy of \(G_n\), giving the second bound. The point
from Proposition~\ref{prop:block52} attains both bounds.

For the last comparison, recall why no tower defining
\(\mathcal R_d\), with \(d<n\), can have a normal closure
group containing \(A_n\) even as a section (a quotient
of a subgroup). A single step has a permutation group
of order at most \(d!\) or a solvable group. Both exclude
this simple section since \(d!<n!/2\). Exclusion of a
fixed nonabelian simple section passes to subgroups,
quotients and extensions. Indeed under any surjection
of a subgroup onto the simple group the intersection
with the normal kernel maps either onto it or trivially.
On taking normal closures up the tower, the new kernel
embeds in a product of groups of the conjugate steps,
by restriction to the compositum of their normal closures
over the old normal field. This proves the assertion
by induction. Two elements built in separate towers can
be built in a common one by base change, which preserves
both allowed types of step. Thus \(d\ge n\) for any point,
and adjoining \(\theta_j\) and then one square root
suffices with \(d=n\), where \(\theta_j\) here denotes
any root in the construction of \(L_j\).

Finally, if a single element of \(U_\infty\) is moved
by the central involution in any factor, the same
stabiliser argument puts a copy of \(G_{n_j}\) in its
normal closure group. Since every \(n_j>b\), all
elements in \(U_\infty\cap\mathcal R_b\) belong to
\(N\). This proves the equality of intersections.
\end{proof}

\begin{example}\label{ex:sextic52}
Here is one finite factor illustrating the three bounds.
Take \(p=631\) and
\[
           f=Y^6-24Y^4+Y^3+144Y^2+Y-126 .
\]
At \(-4,-3,-2,0,2,3,4\) the values are
\(62,-75,120,-126,140,-15,198\), so all six roots
are in \((-4,4)\). The polynomial is irreducible modulo
\(13\). Modulo \(2,631,263\) it factors into a linear
factor and an irreducible quintic, with linear roots
\(0,262,50\), respectively. Modulo \(3529\) it equals
\[
 (Y+1197)(Y+1713)(Y+1560)^2(Y^2+1028Y+275).
\]
The double root is the only repetition, and
\(f(-1560)\equiv230\cdot3529\bmod3529^2\).
For \(g=631-16Y^2\) one has
\[
 \operatorname{Res}(f,g)=14661913237856241,\qquad
 v_7(\operatorname{Res}(f,g))=1 .
\]
The reduction \(Y(Y+1)(Y-2)(Y^3+Y^2+3)\) of \(f\)
modulo \(7\) is separable and meets \(g\) only at \(2\).
Thus just one radicand has valuation one there.
The proof of Proposition~\ref{prop:block52} applies
with \(Q=3529,T=7,U=13\).
At \(263\), the linear radicand is \(81=9^2\bmod263\),
and the norm for the quintic is
\(16/81=208=58^2\bmod263\). The local degree is five.

In this single Galois field the point
\((4\theta,\sqrt{631-16\theta^2})\) has degree
\(12\) and its normal closure has degree
\(2^6\cdot6!=46080\). Every point of this circle in
the field has degree at least \(12\) and generates
the whole field on taking normal closure. The least
tower bound is \(6\). In contrast the circle for \(263\)
has no field point. This example does not prescribe
which primes the infinite construction will assign.
\end{example}

\section{Decision procedures and finite extensions}
\label{sec:decide52}

The proof of the upper bound needs an algorithm that
stops at a finite layer. Knowing only that the Galois
group is a product would not provide one. At a given
odd prime \(q\) all steps after stage \(q\) have odd
local degree, with just one possible exception. If
\(q=p_j\), the field \(L_j\) can enter much later.
Taking its central fixed field removes even this exception.

\begin{theorem}\label{th:quad52}
For every \(a\) and every finite totally real extension
\(E/F_a\), solubility of one inhomogeneous quadratic
equation over \(E\), with any number of unknowns and
coefficients in \(E\), has Turing degree \(W_a\).
This degree is already attained on the circles
\(X^2+Y^2=p_{a,e}\), and on the ternary equations
\(X^2+Y^2-p_{a,e}Z^2=p_{a,e}\), also over any ring
between \(\mathcal O_E\) and \(E\).
Over \(E\) the restriction to quadratic parts of
rank at least four is decidable.
Over every finite extension of \(N\), quadratic
solubility in all ranks is decidable.
\end{theorem}
\begin{proof}
Write \(E=BF_a\) for a finite totally real number
field \(B\), by adjoining finitely many generators.
The analogous description \(BN\) holds for an arbitrary
finite extension of \(N\), allowing a nonreal number
field \(B\). We use the generators of \(B\) as finite
data for the algorithms.

\paragraph{Stabilisation at finitely many places.}
Diagonalise and complete squares. A surviving linear
term in a radical direction gives a solution. Rank
zero, zero target after translation and rank one
are decided directly or by Lemma~\ref{lem:factor52}.
For a nonsingular quadratic form \(Q_0\) of rank
\(d\ge2\) and nonzero target \(t\), test isotropy of
\(\Phi=Q_0\perp\langle-t\rangle\). A nonzero isotropic
vector with last coordinate zero would make \(Q_0\)
isotropic, so it would contain a hyperbolic plane and
represent \(t\).

Take a truncation with \(B\) adjoined containing the
coefficients, after at least one pair has been processed.
Every real embedding extends as a real embedding, since
the later factors are totally real. Thus a definite
real form remains definite at a real place. When
\(d\ge4\), isotropy at every finite place follows from
dimension at least five, so the real tests and
Hasse--Minkowski already decide this case~\cite{Quad51}.

In the two remaining ranks form the finite set \(T_0\)
consisting of \(2\) and the primes under places where
some diagonal entry of \(\Phi\) is a nonunit. Outside
this set nonsingular reduction in dimension at least
three over a finite field of odd characteristic gives
isotropy by Hensel lifting. For \(BN\) pass at least
through stage \(\max T_0\). For \(BF_a\) do this and
also find every \(p_j\in T_0\) with \(j=\langle a,e\rangle\).
This is a finite computation since the primes increase.
Ask the \(W_a\)-oracle for each of these \(e\), and
wait for all affirmative pairs to be processed.

All subsequent local extensions over the places in
\(T_0\) have odd relative degree. At odd primes this
follows from the prescribed set \(S\), the fact that
\(r_j>s\) at its step and the removal of the involution
in every unused full factor. In particular the
central fixed factors from indices with first entry
different from \(a\) require no oracle. At two the
truncation of \(F_a\) already contains \(i\) locally,
and for \(N\) all local degrees there are odd.
Base change to a completion containing \(B\) preserves
the odd degree assertion, since the incoming unramified
odd extensions are Galois.

Apply the number field isotropy algorithm~\cite{Quad51}
at this truncation with \(B\) adjoined. An affirmative
answer persists. A negative answer gives a permanent
real obstruction or an anisotropic form over a completion
above \(T_0\). Anisotropy persists in odd degree. Indeed
take a counterexample of least odd degree \(m\), and
write a witness as relatively prime coordinate polynomials
of degrees below \(m\) modulo an irreducible polynomial
of degree \(m\). The form evaluated on these polynomials
has degree twice their largest degree by anisotropy of
the leading vector. Dividing out the irreducible polynomial
leaves a polynomial of positive odd degree less than
\(m\). Reduction at any irreducible factor of odd degree
gives a smaller counterexample. This proves the upper
bounds, since any global point in the union occurs at
a finite stage.

\paragraph{Lower bounds.}
For any given \(B\) totally real, every sufficiently
late \(p_j\) splits completely in its normal closure.
For \(j=\langle a,e\rangle\) with \(e\notin W_a\)
the odd unramified obstruction of Lemma~\ref{lem:prime52}
then persists after adjoining \(B\). The valuation of
\(p_j(1+Z^2)\) is odd for every \(Z\), since \(-1\)
is a nonsquare in the residue field. This also excludes
the ternary equation. Positive inputs always have integral
points with \(Z=0\). The argument for a given prime
works over any intermediate ring, since it either gives
integral points or excludes field points.
For a fixed \(a,B\) this proves equality of the test
sets with \(W_a\) up to finitely many inputs, sufficient
for Turing equivalence. One can moreover use arbitrarily
late indices for a uniform reduction, as detailed below.
\end{proof}

\begin{corollary}\label{cor:uniform52}
One may impose \(p_j\equiv-1\bmod (j+1)!\) at assignment
and repeat each input infinitely often. In this version
the reduction for a specified totally real \(B\) works
uniformly, even with a prescribed lower bound for
the primes and a prescribed congruence
\(p\equiv-1\bmod m\), \(m\ge1\).
\end{corollary}
\begin{proof}
Include \(\Q(\zeta_{(j+1)!})\) in the compositum used
for the Chebotarev condition. Complex conjugation has
the required action. Replace the pairing by a computable
bijection of triples \(j=\langle a,e,k\rangle\), testing
only \(e\in W_a\), and use first entry \(a\) in the
selection of the full factor as before. The preceding
algorithms are unchanged with this indexing. Given \(B\)
and \(e\), search over \(k\) for a prime large enough,
satisfying the congruence and splitting completely in
the normal closure of \(B\). The search terminates by
the assignment rule. This gives the stated reduction,
including the case of arbitrary intermediate rings for
the indicated families of equations.
\end{proof}

\begin{corollary}\label{cor:arity52}
Choose \(W_a\) computably enumerable complete. In every
finite totally real extension \(E/F_a\), the least
number of variables giving undecidability over the
field and over \(\mathcal O_E\) is two, and the least
total degree is two. Both minima hold simultaneously.
In three and four variables the integral points of
the smooth quadrics
\begin{equation}\label{eq:q52}
    X^2+Y^2-pZ^2-2p^2\sum_{i=4}^k T_i^2=p,\qquad k=3,4,
\end{equation}
with \(p\) taken from the reduction, are either absent
or Zariski dense, and distinguishing the alternatives
is undecidable. For \(k=4\) every input has a rational
point. For either \(k\) a corresponding undecidable
problem over the field is existence of a nontrivial
zero of a nonsingular homogeneous quadratic form.
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:quad52}, restricting to primes
split in the normal closure of the finite base \(B\).
Finitely many exceptions can be omitted, or one can
use Corollary~\ref{cor:uniform52}. Factorisation and
integrality testing decide univariate solvability.
For a linear equation over the integer ring, test
ideal membership in a finite number field containing
the coefficients. Failure for a nonzero ideal has a
strict valuation obstruction which persists in all
extensions, and a zero ideal is immediate.

On a negative input the factor
\(1+Z^2+2p\sum T_i^2\) is a unit at the indicated place
for integral coordinates. On a positive input take
\((x,y)\) from the construction and set the remaining
coordinates to zero. For \(D=p,2p^2\) take a Pell
solution \(u^2-Dv^2=1\) with \(u>1,v>0\). The powers
of
\[
              (A,B')\mapsto(uA+DvB',vA+uB')
\]
preserve integrality and \(A^2-D(B')^2\). Their closure
is the one-dimensional torus of these transformations
over \(\overline\Q\), by diagonalising with
\(A\pm\sqrt D B'\). Thus the closure of the integral
points is stable under that torus, since its inverse
image under each orbit map is closed and contains the
powers.

Apply the transformation to \((X,Z)\) once to obtain
\(XZ\ne0\), interchanging \(X,Y\) initially if needed.
The tangent vectors for \((X,Z)\) and \((Y,Z)\) are
\((pZ,0,X)\) and \((0,pZ,Y)\) in the first three
coordinates. For \(k=4\) the torus for \((X,T_4)\)
adds a vector with last coordinate \(X\). The product
map obtained by applying these tori successively
has rank \(k-1\) at the identity. Its image is dense
by dimension in the geometrically integral quadric.
The projective closure has rank \(k+1\). For \(k=4\)
it is indefinite in five coordinates, hence isotropic
over \(\Q\) by Hasse--Minkowski. Isotropy at infinity
also gives an affine point by a hyperbolic plane in
the quadratic part.

Finally use \(X^2+Y^2=pZ^2\) and
\(X^2+Y^2=p(Z^2+T_4^2)\) for the homogeneous problems.
The same valuation argument excludes nontrivial
zeros on negative inputs. A circle point gives a zero
with \(Z=1\) on every positive input.
\end{proof}

The Galois fields used here contain infinitely many
distinct algebraic integers all of whose conjugates
have absolute value below four. Indeed the roots
\(\theta_j\) have strictly increasing degrees and lie
even in \(N\). No finiteness assertion for elements of
bounded height follows in these fields. The point of
the construction is control of the Galois groups and
of the least degrees of points. The map to the primes
is computable, with no polynomial dependence on the
input asserted. In particular none of the reductions
above eliminates the use of algebraic integers of
unbounded degree.

\section*{Reproducing the example}
Run \texttt{python3 -B checks/check\_group52.py}
with assertions enabled and compare the output with
\texttt{checks/group52.json}, allowing for the interpreter
version. The computations use exact integer arithmetic
for sign changes, irreducibility over finite fields,
the Sylvester determinant and the local congruences
in Example~\ref{ex:sextic52}. They do not verify the
infinite construction or the decision results.
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}